\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={How much of a key must attention remember?},
pdfsubject={Bits for softmax attention over two norm balls}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\eps}{\varepsilon}

\newcommand{\sign}{\operatorname{sign}}

\newcommand{\emptyout}{\mathsf{EMPTY}}
\newcommand{\B}{\mathbb B}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries How much of a key must attention remember?\par}
\vspace{.44em}
{\large A sharp memory boundary for softmax on two norm balls\par}
\vspace{.55em}
{\normalsize Kunal Tyagi\par}
{\small\href{mailto:hello.jay.tyagi@gmail.com}{\textnormal{hello.jay.tyagi@gmail.com}}\par}
\vspace{.22em}
{\small 1 January 2027}
\end{center}

\begin{abstract}
We compare the information needed to retain a single vector with the information needed to answer every softmax query on a weighted history. Keys in $\R^d$ and values in $\R^D$ have unit $\ell_r$ norm or less. Queries have unit $\ell_s$ norm or less and output error is measured in the dual norm. Write $\alpha=1/r+1/s-1$. For $\alpha>0$, at fixed logit scale, a deterministic summary uses $O(\eps^{-1/\alpha}\log((2+d+D+U)tW/\eps))$ bits for $t$ rows of integer weight at most $W$. It works through every binary merge tree. It tolerates arbitrary attenuation, including deletion, on a bounded number of tags from a universe of size $U$, with bounded incidence per row. The error includes relative accuracy on the remaining mass even when its fraction tends to zero. For polynomial horizons and universes, in high enough dimension, two rows already force the same order of bits. For $\alpha\le0$ two rows require linear space in dimension at fixed small error, even without tags. At the Euclidean boundary a history of order $1/\eps$ rows can force $\Omega(d/\eps)$ bits for scalar responses when $d\gtrsim 1/\eps$. The proof groups rows by common tags while retaining estimates of the exceptional parts, then compresses signed tensor coordinates with a scale that varies by degree. Finite tests exhibit large constants and regimes in which simple sampling is more accurate.
\end{abstract}

\section{The cost of a query family}

Consider a memory with just two entries. Give them opposite keys $x,-x$ and scalar values $1,-1$. The answer at query $u$ and scale $R>0$ is
\[
                       \tanh(R\langle u,x\rangle).
\]
For bounded arguments this function has an inverse with bounded derivative. If a retained state must answer \emph{all} queries in a ball, we can choose one to distinguish two candidate keys. Thus the cost of remembering a single key in the dual distance of the query ball is already a lower bound. Is there a second cost, perhaps much larger, for remembering the interactions of a long history?

There are reasons to expect one. Each order of the exponential gives a moment tensor. Its dimension grows as a power of $d$. Hiding almost all the rows by a filter can turn a small absolute error in one tensor into an arbitrarily large relative error. And a bound on the number of selected rows still leaves the need to encode each of their coordinates.

Our answer depends sharply on the geometry of the read operation. In one regime the single-vector obstruction captures the entire order of the answer, including coordinate indices and precision, even for rare filtered reads. A change in the query ball can eliminate that regime. Table~\ref{tab:phase} gives examples. The distinction is about a uniform guarantee on a given memory. A system evaluated on typical queries from a learned distribution may behave very differently.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}cccl@{}}
\toprule
Key and value & Query & Output error & Bits at dimension $n=d+D$\\
\midrule
$\ell_1$ & $\ell_1$ & $\ell_\infty$ & $\Theta(\eps^{-1}\log n)$\\
$\ell_2$ & $\ell_1$ & $\ell_\infty$ & $\Theta(\eps^{-2}\log n)$\\
$\ell_1$ & $\ell_2$ & $\ell_2$ & $\Theta(\eps^{-2}\log n)$\\
$\ell_{4/3}$ & $\ell_2$ & $\ell_2$ & $\Theta(\eps^{-4}\log n)$\\
$\ell_2$ & $\ell_2$ & $\ell_2$ & $\Omega(n)$ at fixed small error\\
\bottomrule
\end{tabular}
\caption{All balls have radius one. Take $t\ge2$ and sufficiently small $\eps$ at fixed $R>0$. Positive-exponent rows assume $n\ge\eps^{-2/\alpha}$ and polynomial bounds on $tW$ and $U$. The Euclidean lower bound already holds in the key dimension with a scalar readout.}\label{tab:phase}
\end{table}

\section{Model and main result}

Let $\B_a^m$ denote the unit ball of $\ell_a^m$, $1\le a\le\infty$, with $1/s+1/s'=1$. Fix $R>0$, $r,s\in[1,\infty]$ and integers $p,q\ge0$. Row $i$ consists of
\[
 x_i\in\B_r^d,\quad v_i\in\B_r^D,\quad
 w_i\in\{1,\ldots,W\},\quad S_i\subseteq[U],\quad |S_i|\le p .
\]
Here $d,D\ge1$. A query consists of $u\in\B_s^d$, a set $F\subseteq[U]$ of size at most $q$ and multipliers $b_a\in[0,1]$ for $a\in F$. Define
\begin{equation}\label{e:score}
 g_i=w_i\exp(R\langle u,x_i\rangle)\prod_{a\in F\cap S_i} b_a,
 \qquad (Z,N)=\sum_i g_i(1,v_i).
\end{equation}
An empty product is one. A hard exclusion takes all $b_a=0$. Whenever $Z=0$, the decoder must say $\emptyout$ exactly. Otherwise it must return $\widehat Z>0$ and $\widehat y$ satisfying
\begin{equation}\label{e:metric}
 \left|\widehat Z/Z-1\right|\le\eps,\qquad
 \nm{\widehat y-N/Z}_{s'}\le\eps .
\end{equation}

\smallhead{What counts as memory.}
Two states can be combined without the original rows. Every binary tree and every node must work for every query. Different trees may give different bit strings. We count retained bits including indices, counters and precision. Public model parameters and accuracy are common to encoder and decoder. The bit count excludes transient workspace. Section~7 also gives arithmetic operation bounds for sparse evaluation. We allow exact input comparisons for initial rounding, exact query arithmetic and exact zero tests on multipliers. Finite rational inputs suffice for the lower bounds. We give no precision or time bound for reading arbitrarily small real multipliers.

\begin{theorem}[Cost of retaining a history]\label{th:main}
Put $n=d+D$ and $\alpha=1/r+1/s-1$. Constants below may depend on $R,r,s,p,q$.
\begin{enumerate}
\item If $\alpha>0$, write $K=\eps^{-1/\alpha}$. There is a deterministic mergeable state satisfying \eqref{e:metric} with
\[
             O\bigl(K\log((2+n+U)tW/\eps)\bigr)
\]
bits at every node with $t$ leaves, for $0<\eps\le1/2$.
\item If $\alpha>0$, $n\ge K^2$ and $t\ge2$, any state needs $\Omega(K\log n)$ bits for sufficiently small $\eps$.
\item If $\alpha\le0$, $t\ge2$ and $\eps$ is sufficiently small, any state needs $\Omega(n)$ bits. With a scalar value, $\Omega(d)$ bits are necessary even if only the normalized output is requested.
\end{enumerate}
The lower bounds hold with no tags, unit weights, a prescribed length $t$ and arbitrary offline encoding. They include randomized algorithms with probability at least $2/3$ of simultaneous success for every given history.
\end{theorem}

The first two bounds coincide in order when $tW$ and $U$ are polynomial in $n$ with fixed exponents. The result leaves open the optimal dependence on $t$ at arbitrary horizons and the full low-dimensional rate. The lower bound for $\alpha\le0$ applies even to a subclass with bounded dot products. No argument here transfers that lower bound to average prediction error.

\section{What follows from earlier work}

\smallhead{Which unit is being counted?}
Attention coresets such as \cite{liberty} control how many input rows are retained. Storing a retained row can require a large number of bits. Our output need not be supported on past rows. Conversely our result gives no small positive subset. The streaming literature includes compression barriers \cite{haris}, discrepancy-based upper bounds \cite{balance} and other sharp tradeoffs \cite{chen}. He and Yu \cite{he} already study bits, prefix observability and simultaneous queries over finite orthogonal dictionaries. The setting here allows continuous signed keys and values in two arbitrary dimensions and asks for a norm-dependent comparison with a single vector. The temperature parameter $R$ stays fixed. We cannot apply our upper bound at a growing logit scale with unchanged constants.

\begin{table}[!ht]
\centering\small\renewcommand{\arraystretch}{1.09}
\begin{tabular}{@{}p{.23\linewidth}p{.31\linewidth}p{.37\linewidth}@{}}
\toprule
Setting & Resource & Query requirement\\
\midrule
Euclidean coresets \cite{liberty}&
$O(\sqrt d\,e^{R+o(R)}/\eps)$ rows &
Uniform on a Euclidean ball for a fixed data set\\
Streaming \cite{balance,chen}&
Streaming storage with discrepancy or polynomial approximation &
Attention along a stream, with dimension and norm parameters\\
He and Yu \cite{he}&
Deterministic bits grow as
$\log\min(L,H)$ at fixed dictionary and error &
All prefixes with a free clock, $L$ cycles and suffix budget $H$\\
Set systems \cite{bgp}& Static sparsity via chain length &
Relative approximation of set masses\\
This paper & Retained bits, Theorem~\ref{th:main} &
Simultaneous answers after arbitrary merges, including nearly empty filtered reads\\
\bottomrule
\end{tabular}
\caption{The resources differ. A retained row can itself require many bits, and a simultaneous all-query lower bound need not apply to success on one specified read.}
\end{table}

\smallhead{Which parts of the proof are classical?}
The entropy exponent of the map $\ell_r^m\to\ell_{s'}^m$ comes from the classical theory of entropy numbers, surveyed in \cite{entropy}. Sparse recovery and inner product estimates have a large deterministic literature \cite{nelson}. Feature maps for attention and Taylor contractions are established ideas \cite{performer,taylor}. In particular Kutzkov \cite[\S3]{kutz} applies frequent-items methods to streamed outer products of nonnegative vectors. The deficit proof for arbitrary merges is closely related to Agarwal et al.\ \cite{merge}. A classical static covering result by itself does not give an update rule that preserves this rate under repeated joins, splitting and filtering.

\smallhead{Why group rows?}
For binary selectors the chain-length approach \cite{bgp} already gives static weighted sparsifiers. In an earlier private manuscript \cite{private} a related approach handles sparse inhibitory tags through merges with a large dependence on the number of possible witness levels. A sparse-alphabet construction in the OpenAI sunflower paper \cite{sun} motivated the question of which names can be forgotten. Keeping only the common part of each family loses mass information. We use the common part to \emph{decide when an entire block is invisible}. Inside a visible block we retain an estimate of the original petals, including their correlations with continuous content. The elementary conditioning step is related to standard spread arguments \cite{spread}. No conjectural sunflower bound is used.

\smallhead{Proof structure.}
We first prove the single-vector obstruction. We then show that only a bounded number of blocks are necessary to convert additive estimates to estimates relative to surviving mass. A second invariant converts signed, coordinatewise errors to the desired dual norm. Finally we allocate precision across tensor degrees. Without tags one can skip Section~\ref{s:blocks} and use a single block throughout.

\section{Two rows and the entropy of one vector}

\begin{proof}[Proof of the lower bounds in Theorem~\ref{th:main}]
For the larger of $d,D$, write $m_0=\max(d,D)$. In the key case, encode $x$ using $\lfloor t/2\rfloor$ copies of $(x,e_1)$ and the remaining copies of $(-x,-e_1)$, all untagged and with unit weights. The first coordinate equals
\[
 \tanh\left(R\langle u,x\rangle+c_t\right),\qquad
 c_t=\tfrac12\log\!\left(\frac{\lfloor t/2\rfloor}{\lceil t/2\rceil}\right).
\]
Use only vectors in both $\B_r^{m_0}$ and $\B_{s'}^{m_0}$. Duality chooses $u$ with $\langle u,x-y\rangle=\nm{x-y}_{s'}$. Use the actual query $u/\max(1,R)$. The effective scale is $R_0=\min(1,R)$. Both dot products before scaling are in $[-1,1]$, and $|c_t|\le(\log 2)/2$. The responses differ by at least $\lambda\nm{x-y}_{s'}$ with
$\lambda=R_0/\cosh^2(R_0+(\log 2)/2)>0$. In the value case take $t$ copies of a zero key with value $x$. The same lower bound follows without a choice of query.

For $\alpha>0$ let $m=\lfloor cK\rfloor$ with $c>0$ sufficiently small and $\eps$ sufficiently small that $m\ge 2$. Take a family of $m$-subsets of $[m_0]$ at symmetric difference greater than $m$. A greedy selection yields at least $\exp(\Omega(m\log(m_0/m)))$ sets for $m_0/m$ sufficiently large. Indeed each selected set removes at most
\[
 \sum_{j\le m/2}\binom mj\binom{m_0-m}j
 \le 2^m(2e m_0/m)^{m/2}
\]
out of at least $(m_0/m)^m$ possibilities. Put a common amplitude on the selected coordinates, the largest power of two at most $m^{-1/r}$. The resulting vectors meet both constraints and have pairwise distance at least $m^{-\alpha}/2$ in $\ell_{s'}$, also for $s'=\infty$. Choose $c$ so the response separation exceeds $2\eps$. Since $m_0\ge n/2$ and $n\ge K^2$, the logarithm of the family size is $\Omega(K\log n)$.

For $\alpha\le0$ take sign vectors with a common dyadic amplitude in $(m_0^{-1/s'}/2,m_0^{-1/s'}]$. These also belong to both balls since $1/r\le1/s'$. A greedy binary code at Hamming distance at least $m_0/4$ has exponential size, by the binomial tail bound. Its dual-norm separation is bounded below by a positive constant, including at $s'=\infty$. We may take the key case alone for the scalar-output claim.

For a deterministic decoder, no two selected instances can be successful with the same state. For randomized encoding and decoding fix the entire random tape on a uniform draw from the packing, with at least two thirds of the instances successful. Counting states gives the same order of lower bound. The argument only needs the finite collection of pairwise witnessing queries. Rational queries can approximate these with enough slack. A separate probability guarantee for each fixed query does not justify this counting step.
\end{proof}

\subsection{When many rows cost more than a single key}

In Euclidean geometry a single key at scale one takes
$\Theta(d\log(1/\eps))$ bits for the opposite-key experiment.
Indeed maximal separated subsets of the Euclidean unit ball give
the lower bound by volume and the preceding inverse-slope estimate.
A net of mesh $c\eps$ has size at most $(1+2/(c\eps))^d$ by
disjoint balls. It also controls relative mass by bounding each
logit change. A longer history can cost polynomially more.

\smallhead{Subspace lower bound.}
Take $r=s=2$, $R=1$, scalar values and no tags.
For $k=\lfloor .005/\eps\rfloor$ with $1\le k\le d/2$,
there are unit-weight histories of length $4k$ requiring
$\Omega(kd)$ bits even for the normalized output alone.

To see this, take a maximal $.8$-separated set of
$(d-k)\times k$ matrices in the operator norm unit ball.
Its $.8$-balls cover, so volume gives at least
$(1/.8)^{k(d-k)}$ matrices. For matrices $A,B$ choose
a unit $v$ with $\nm{(A-B)v}_2\ge .8$.
Let $V,W$ be their graphs and $u=(v,Av)/\nm{(v,Av)}_2$.
The map $(x,y)\mapsto y-Bx$ vanishes on $W$ and has
norm at most $\sqrt2$. Thus the distance of $u$ to $W$ is
at least $.4$ and $\nm{P_Wu}_2^2\le .84$.

For each graph choose an orthonormal basis $b_1,\dots,b_k$.
Use the two keys $\pm b_i$ with value $+1$ for every $i$ and
$2k$ zero keys with value $-1$. The response is $N/(4k+N)$
where $N=\sum_i(2\cosh\langle u,b_i\rangle-2)$.
By the even power series,
$z^2\le2\cosh z-2\le1.087z^2$ for $|z|\le1$.
At the chosen query $N_V\ge1$ and $N_W\le1.087\cdot .84$.
Subtracting the two fractions gives a gap at least
$4k(1-1.087\cdot.84)/(4k+1.087)^2>.013/k>2\eps$.
The counting argument still applies, and inward rational
approximations preserve the strict gaps in this finite family.
This establishes a history cost at the Euclidean boundary.
It does not classify every pair of exponents with $\alpha=0$.

\subsection{How scale and tags can multiply the price}

For $\alpha>0$ and $D\ge K^2$, the value packing used above
works at any fixed multiple of $\eps$ by changing its constant.
At $R\ge1$ take $m=\min(d,\lfloor e^R\rfloor)$ unit-weight rows
with keys $e_i$ and independent choices of packed values $v_i$.
Writing $y$ for the response and $\bar v=y(0)$,
\[
      (e^R+m-1)y(e_i)=(e^R-1)v_i+m\bar v .
\]
Thus all values can be recovered to within $6\eps$ from approximate
reads, forcing $\Omega(mK\log D)$ bits.
For $U\ge p+q$ take instead every $p$-subset of $[p+q]$ as a tag set.
Its complement isolates exactly that row. Even zero keys suffice
to require $\Omega(\binom{p+q}p K\log D)$ bits.
Both costs can be multiplied by using each tag set for a separate
copy of the first construction, at the corresponding product length.

\smallhead{Scalar version.}
For $R\ge4$ and $d$ sufficiently large relative to $K^2$, take
$m=\min(\lfloor d/2\rfloor,\lfloor e^{R/4}\rfloor)$ address
coordinates. For each address $i$ retain two rows with keys
$(e_i\pm x_i)/2$ and respective signs $\pm1$, with the packed
vectors $x_i$ on the remaining coordinates. Query
$e_i/2+2w/R$ or $2w/R$ for any $w\in\B_s^{d-m}$.
All unit ball constraints hold by the triangle inequality.
Subtracting the second numerator from the first leaves
$2(e^{R/4}-1)\sinh\langle w,x_i\rangle$.
From \eqref{e:metric} a numerator is available to within
$3\eps Z$, and both masses are $O(m+e^{R/4})$. Thus the
hyperbolic sine is available to $O(\eps)$, and its inverse
is 1-Lipschitz. Duality and the packing imply
$\Omega(mK\log d)$ bits. This argument uses the relative
mass guarantee as well as the normalized answer.
\section{A bounded family of blocks for rare reads}\label{s:blocks}

For a hard mask $F$, put $M_F=\sum_{i:S_i\cap F=\varnothing}w_i$. A global error of $\eps\sum_i w_i$ is of little use when $M_F$ is one. We seek a decomposition such that each block is either provably absent or contributes a constant fraction of its own weight. The decomposition can split the weight of a row.

A block $B$ represents conceptual nonnegative weights $a_i(B)$ summing to $w_i$ across blocks for each row. Its mass $M_B=\sum_i a_i(B)$ is a positive integer. Its center $C_B$ is contained in every $S_i$ with $a_i(B)>0$. A center may be empty. We retain only the center, mass and the summaries constructed in the next section. The weights $a_i(B)$ are a proof device. Call a block visible if $F\cap C_B=\varnothing$.

\begin{lemma}[Balanced blocks]\label{l:balance}
For $p,q\ge1$ there is a deterministic rule retaining at most $(2q)^j$ blocks of center size $j$, for $0\le j\le p$. At every node and for every hard mask, each visible block satisfies
\begin{equation}\label{e:balance}
             \sum_{i:S_i\cap F=\varnothing}a_i(B)
             \ \ge\ 2^{|C_B|-p} M_B .
\end{equation}
During one binary merge at most $L=2(p+1)\sum_{j=0}^p (2q)^j$ group operations are needed. Each operation adds blocks, or proportionally splits selected blocks once and then adds equal-mass pieces.
\end{lemma}
\begin{proof}
Start a singleton with center $S_i$ and mass $w_i$. Take the union of the two child families. Combine equal centers by adding their masses and summaries. This preserves \eqref{e:balance}. If more than $(2q)^j$ distinct $j$-centers remain, start with that family. While a tag outside the common intersection occurs in more than $1/(2q)$ of the current centers, restrict to centers containing that tag. Fix all choices by a public order.

After $a$ restrictions, more than $(2q)^{j-a}$ distinct centers remain and at least $a$ tags are common. The process cannot reach $j$ restrictions, since distinct $j$-sets cannot share $j$ tags. At termination the intersection $C$ has size less than $j$, and each tag outside it occurs in a fraction at most $1/(2q)$.

Let $m$ be the smallest mass of a selected block. Take a piece of mass $m$ from each selected block by scaling every conceptual weight by $m/M_B$. Retain a positive excess under the old center. Add all pieces into one new block with center $C$. If $F$ avoids $C$, a union bound shows that at least half the selected centers avoid $F$. Each such piece contributes at least $2^{j-p}m$ by the previous invariant. Equal piece masses imply a surviving fraction at least $2^{j-1-p}\ge 2^{|C|-p}$. If $F$ meets $C$, every contributing row is excluded. The invariant is needed only after all pieces have been added.

Each coalescence or group replacement reduces $\sum_B (1+|C_B|)$ by at least one. At least one $j$-center disappears in a replacement, and at most one smaller center is added. The initial potential is at most $L$. Repeat until neither duplicates nor overflows remain. All positive masses stay integral although the individual conceptual row weights can be fractional.
\end{proof}

Consequently for any hard mask,
\begin{equation}\label{e:visible}
 M_F=0\ \Longleftrightarrow\ \text{no block is visible},\qquad
 \sum_{B\ {\rm visible}} M_B\le 2^p M_F .
\end{equation}
For $pq=0$ discard all tags, use one block with empty center and take $L=1$. We can set $p=q=0$ in the rest of the construction in this case.

\smallhead{Example.}
With $q=1$ and three different singleton centers, no outside tag occurs in more than half the family. If the masses are $1,4,9$, the operation forms one empty-centered block of mass three and keeps two singleton blocks of masses three and eight. A ban on the largest tag suppresses the eight immediately. Inside the new block one of the three units is still forbidden. Its contribution has to be estimated from the original tags. Replacing the three original supports by the empty set in the tensor would give the wrong answer.

\section{Signed counters that survive splitting}\label{s:counters}

Assume $\alpha>0$, hence $1\le r<s'\le\infty$. For now let $z_i$ be any signed vector in a common $\ell_r$ unit ball. For a block write $M=M_B$ and $T=\sum_i a_i(B)z_i$. We need to store an approximation of $T$ without retaining the $z_i$.

\begin{lemma}[Coordinate compression]\label{l:counter}
For a dyadic $h=2^{-b}\le1$ with integer $b\ge0$, set $J=\lceil h^{-r}\rceil$. A dictionary of at most $J$ signed counters per block can maintain
\[
 \nm{T-c}_\infty\le 3Mh,\qquad
 \nm{T-c}_r\le M,\qquad
 \nm{T-c}_{s'}\le M(3h)^{r\alpha}
\]
through every operation of Lemma~\ref{l:balance}. At $t$ leaves each counter value uses $O(\log(2LtW/h))$ bits in addition to its coordinate index. For $h=1$ the all-zero estimate suffices.
\end{lemma}

\begin{proof}
Write $Q_a$ for coordinatewise rounding to a multiple of $a$ toward zero. At the leaf use $\tilde z_i=Q_h(z_i)$, storing $w_i\tilde z_i$. Each surviving coordinate originally had magnitude at least $h$. Thus at most $h^{-r}$ survive and
\[
 \nm{\tilde z_i}_1\le h^{1-r}\sum_j |z_{ij}|^r\le h^{1-r}.
\]
At an addition, sum the input dictionaries coordinate by coordinate. If more than $J$ entries are nonzero, let $\theta$ be the $(J+1)$st largest absolute value. Replace each entry $a$ by $\sign(a)(|a|-\theta)_+$. Set $\theta=0$ when no pruning is needed. This handles ties.

For a split with fractions $\rho$ and $1-\rho$, take $Q_{\delta(t)}(\rho c)$ and $Q_{\delta(t)}((1-\rho)c)$ separately from the old dictionary, where
\[
             \delta(t)=2^{-\lceil\log_2(10Lt^2/h)\rceil}.
\]
Discard zero-mass pieces. The grids are nested as $t$ increases. Addition and thresholding preserve the current grid. In particular each split incurs at most one rounding per coordinate on either ancestral path.

\smallhead{An additive deficit.}
Put $\widetilde T=\sum_i a_i(B)\tilde z_i$ and
$D_B=Mh^{1-r}-\nm{c}_1$. Maintain $D_B\ge0$ and
\begin{equation}\label{e:potential}
 \nm{\widetilde T-c}_\infty\le D_B/(J+1)+M\kappa_B .
\end{equation}
The leaf has $\kappa_B=0$. Addition can only increase the deficit relative to the sum of child deficits, by the triangle inequality. Pruning increases it by at least $(J+1)\theta$, paying for the increase of at most $\theta$ in coordinate error. Take the maximum child $\kappa$ at a join. When retaining a fraction $\rho$ of a block, the new deficit is at least $\rho D_B$. Its new mass is at least one because block masses are integral. Increase $\kappa$ by $\delta(t)$ to pay for rounding. This induction permits different descendants of the same block to recombine.

There are at most $L$ split events on a path within one binary merge. The leaf counts along distinct merge nodes of a path strictly increase. Thus
\[
 \kappa_B\le \sum_{a\ge1}L\delta(a)\le h\pi^2/60<h/5 .
\]
Using $D_B\le Mh^{1-r}$ and $\nm{T-\widetilde T}_\infty\le Mh$ proves the first inequality. Without the deficit argument, adding a fresh error proportional to $M$ at every join could give a bound growing with depth.

\smallhead{Cancellation.}
For each coordinate let $N_j\le0\le P_j$ be the negative and positive sums of the \emph{original} weighted entries in the block. The stored value lies in $[N_j,P_j]$. This follows by induction under addition, positive scaling and contraction toward zero. Its distance from $N_j+P_j$ is at most $\max(-N_j,P_j)$, hence at most $\sum_i a_i(B)|z_{ij}|$. Minkowski gives $\nm{T-c}_r\le M$. This estimate charges absolute incoming contributions and survives cancellation in the final sum. Interpolating,
\[
 \nm{T-c}_{s'}\le \nm{T-c}_r^{r/s'}\nm{T-c}_\infty^{1-r/s'},
 \qquad 1-r/s'=r\alpha .
\]
The endpoint $s'=\infty$ uses just the first inequality of the lemma. Finally $|c_j|\le M\le tW$ and $\delta(t)> h/(20Lt^2)$, proving the bit bound. When $h=1$, $\nm{T}_{s'}\le\nm{T}_r\le M$ allows complete omission.
\end{proof}

\section{From moments to uniform normalized answers}

For $p,q$ as above let
\[
 P=\sum_{j=0}^{\min(p,q)}\binom pj,\quad
 A=\sum_{j=0}^{\min(p,q)}\binom qj,\quad
 H=\lceil(2P)^{1/r}\rceil .
\]
Use coordinates indexed by subsets $E\subseteq[U]$ of size at most $\min(p,q)$, the response channel $0,\ldots,D$, and a nondecreasing word $I$ of $\ell$ key indices. Let $m_I$ count its distinct permutations. Put $X_\ell(x)_I=m_I^{1/s'}\prod_{j\in I}x_j$ and $U_\ell(u)_I=m_I^{1/s}\prod_{j\in I}u_j$, including repeated indices. Define
\[
 z_{i,\ell}=\frac1H
 \big(\ind\{E\subseteq S_i\}\big)_E\otimes(1,v_i)\otimes X_\ell(x_i),\qquad
 a_\ell=\frac{R^\ell}{\ell!}.
\]
At degree zero the tensor power is one. The multinomial formula gives $\langle U_\ell(u),X_\ell(x)\rangle=\langle u,x\rangle^\ell$, $\nm{U_\ell(u)}_s=\nm u_s^\ell$ and $\nm{X_\ell(x)}_r\le\nm x_r^\ell$ because $m_I^{r/s'}\le m_I$. This combines repeated words before compression. Product norms give $\nm{z_{i,\ell}}_r\le(2P)^{1/r}/H\le1$. Although this representation is high dimensional, only the coordinates surviving Lemma~\ref{l:counter} are retained.

For a hard mask $F$, use the subset coefficients
$f_F(E)=(-1)^{|E|}\ind\{E\subseteq F\}$. For any $b\in\B_s^{1+D}$,
\begin{align}
 H\langle f_F\otimes b\otimes U_\ell(u),z_{i,\ell}\rangle
 &=\ind\{S_i\cap F=\varnothing\}\langle b,(1,v_i)\rangle
   \langle u,x_i\rangle^\ell . \label{e:read}
\end{align}
This is inclusion--exclusion on $S_i\cap F$. The test tensor has $\ell_s$ norm at most $A^{1/s}$. The vector $b$ is just a dual witness. The implementation leaves the response channel free and computes the vector directly.

\begin{proof}[Proof of the upper bound in Theorem~\ref{th:main}]
Write $C=2^p HA^{1/s}3^{r\alpha}$. 
\smallhead{A schedule accounting for index length.}
Set $\eta=\eps e^{-R}/(8C)$ and
\[
  S=\sum_{\ell\ge0}(1+\ell)^{\alpha/(1+\alpha)}
                  a_\ell^{1/(1+\alpha)},\qquad
  x_\ell=(S/\eta)^{1/\alpha}
        \left(\frac{a_\ell}{1+\ell}\right)^{1/(1+\alpha)}.
\]
Take $h_\ell$ the largest power of two at most
$\min(1,x_\ell^{-1/r})$. Then
\begin{equation}\label{e:alloc}
 \sum_{\ell\ge0} a_\ell h_\ell^{r\alpha}
 \le \sum_{\ell\ge0}a_\ell x_\ell^{-\alpha}=\eta,\qquad
 \sum_{\ell\ge0}(1+\ell)x_\ell
       =\eta^{-1/\alpha}S^{1+1/\alpha}.
\end{equation}
The latter cost is minimal for this continuous relaxation.
Apply H\"older to the product of
$((1+\ell)x_\ell)^{\alpha/(1+\alpha)}$ and
$(a_\ell x_\ell^{-\alpha})^{1/(1+\alpha)}$.
Factorial decay makes both sums finite. Public precomputation
can use any certified upper estimate of $S$ within a factor two
in the formula for $x_\ell$, with at most a constant loss.
For example once $\ell\ge 16(1+R)$ the summands have successive
ratio below $1/2$, so twice the first omitted term bounds the tail.
Omit levels with $h_\ell=1$. Only finitely many are retained by factorial decay. Apply Lemma~\ref{l:counter} independently at each active level on the same blocks.

First check visibility. If every block is invisible, return $\emptyout$. Otherwise for each visible block use its approximate tensors in \eqref{e:read}, multiply by $a_\ell$ and sum over blocks and degrees. In an invisible block the true contraction vanishes, so skip the entire block before any numerical subtraction. Denote the resulting pair by $(\widehat Z,\widehat N)$.

By duality, the vector error of each contraction before weighting is at most
$HA^{1/s}M_B(3h_\ell)^{r\alpha}$. This includes omitted orders. Summing first over visible blocks by \eqref{e:visible}, then over $\ell$ by \eqref{e:alloc}, gives
\[
 \nm{(\widehat Z-Z,\widehat N-N)}_{s'}
 \le M_F\sum_{\ell\ge0} C a_\ell h_\ell^{r\alpha}
 \le \eps e^{-R}M_F/8\le \eps Z/8 .
\]
Here we used $\nm{x_i}_{s'}\le\nm{x_i}_r\le1$, hence $|\langle u,x_i\rangle|\le1$. This also justifies the absolutely convergent exponential series giving the exact contractions.

For general multipliers, independently ban each tag $a\in F$ with probability $1-b_a$. The expected hard-mask pair is precisely \eqref{e:score}. Average the \emph{unnormalized} estimated pairs, interpreting empty contributions as zero. No enumeration is necessary. For block $B$ replace $f_F(E)$ in the contraction by
\[
 \left(\prod_{a\in F\cap C_B} b_a\right)
 \ind\{E\subseteq F\setminus C_B\}\prod_{a\in E}(b_a-1).
\]
Indeed every center tag must be unbanned, and every tag of $E$ must be banned to contribute. On disjoint sets these events are independent. The resulting identity holds in exact arithmetic. This deterministic computation preserves the last error bound by the triangle inequality. Emptiness holds exactly when all positive-probability components are empty. No positive lower bound on a nonzero multiplier is needed.

Since $\nm{N}_{s'}\le Z$, the mass error is at most $\eps Z/8$ and
\[
  \nm{\widehat N/\widehat Z-N/Z}_{s'}\le
    \frac{\nm{\widehat N-N}_{s'}+|\widehat Z-Z|}{\widehat Z}
    \le\frac{2(\eps/8)}{1-\eps/8}<\eps .
\]

\smallhead{Accounting for every index.}
For included levels $1<x_\ell$ and
$J_\ell\le (1+2^r)x_\ell$. The weighted capacity in
\eqref{e:alloc} is therefore $O(K)$ at fixed parameters.
Moreover $S\le C_\alpha(1+R)^2 e^{R/(1+\alpha)}$ by the
geometric tail above and $a_\ell\le e^R$.
Thus for fixed $r,s,p,q$ the weighted capacity per block is
at most
\[
 O_{r,s,p,q}\bigl(K(1+R)^{2+2/\alpha}e^{2R/\alpha}\bigr).
\]
This concerns the index-weighted counter budget. Magnitudes
take $O(\log(2LtW/h_\ell))$ bits each, with
$\log(1/h_\ell)=O_{r,s,p,q}(1+R+\log(1/\eps))$ by the
formula for $x_\ell$. Each index costs
$O_{p,q}((1+\ell)\log(2+n+U))$ bits. Reserve slots with
occupancy bits in public degree order. The leaf count,
centers, masses and delimiters fit within the same bound.
Summing over the bounded family of blocks proves the claim.
\end{proof}

\smallhead{Why the exponent survives.}
The price of a coordinate grid is $h^{-r}$, and its dual-norm error is of order $h^{r\alpha}$. Eliminating $h$ gives the same $\eps^{-1/\alpha}$ as the one-vector packing. The sum over tensor orders is finite even after charging tuple lengths. This step would fail for a generic feature expansion whose coefficient sequence decays too slowly.

\smallhead{Enumerating a leaf.}
After an input scan, one can avoid looping over all words.
Use exact arithmetic including comparisons of powers, with fixed
public degrees and grids. For one tag subset and response channel
let $c$ be the absolute channel divided by $H$. Set
$q_i=|x_i|^r$. Give a sorted word $I$ auxiliary mass
$c^r m_I\prod_{i\in I} q_i$. This dominates the $r$th power
of its stored coordinate. Total auxiliary mass over words,
channels and eligible subsets is at most one.
Any prefix can be discarded if the mass of all its completions
is below $h_\ell^r$. At most $J_\ell$ prefixes survive per depth.

Here is a way to find those prefixes. Store suffix sums of the
$q_i$ on the nonzero input indices. For a nonempty prefix of
length $j$ ending in $i$ with $b$ final copies, fix the earlier
multiplicities. Sum over total copies $b,\ldots,b+\ell-j$ of
$i$, using the multinomial formula on the remaining slots with
mass $\sum_{a>i}q_a$. This gives the entire prefix mass.
To restrict the next index to be at least $k>i$, fix exactly
$b$ copies of $i$ and replace that tail mass by
$\sum_{a\ge k}q_a$. Differences give any interval of next
indices. The empty prefix uses the suffix mass to power $\ell$.
Bisect intervals and prune by their masses. At every bisection
depth the intervals are disjoint, so at most $2J_\ell$ children
need checking after a retained depth. Use the same threshold
on channel mass to discard channels before processing words.
At full words check the actual coordinate. This last check matters
because the multinomial weight can exceed one.

With array input in index order and fixed $p,q$, this gives, for
example, $O((1+\ell)^3 J_\ell\log(2d))$ arithmetic operations per
active degree after the initial key and value scan and fixed
parameter setup. The channel scan can be shared by sorting
nonzero channels once or by a linear-size hierarchy of range
maxima with an additional $O(J_\ell\log(2D))$ search per degree.
Merges use additions, comparisons and selections on sparse lists.
Queries scan retained coordinates, using the factored mask and
multiplying at most $\ell$ query entries per word. These bounds
concern arithmetic operations. Reading dense input still costs
linear time, and writing a dense result costs $\Omega(D)$.

\smallhead{Time horizon.}
Without tags, the split grid is unused. Integer magnitude can
still cost $\log(tW)$ bits. Consider deterministic updates to
a public horizon $T$ with no free clock or length. If two states
after $i<j\le T/8$ copies of the same unit-weight row agree on a
left fold, successive runs of $j-i$ copies preserve that state.
The first repeated length at least $3i$ is at most $3i+j\le T$.
The two masses at $u=0$ require distinct answers for $\eps<1/2$.
Thus $\Omega(\log T)$ bits can be necessary already at fixed
dimension. This lower bound does not multiply by $K$.
For splits one can instead index the grid by node height plus
one. The same path sum works since heights strictly increase.
For trees of height $O(\log t)$ the additional grid precision
is then $O(\log\log(3t))$ bits per counter, separately from its
magnitude. This is a sufficient error schedule.

\smallhead{A block tradeoff.}
In Lemma~\ref{l:balance} use a frequency threshold
$(1-\delta)/q$ with $0<\delta<1$. The same restrictions now
give at most $(q/(1-\delta))^j$ centers per level, and the
visible fraction is at least $\delta^{p-|C_B|}$ by the same
union bound. Update $L$ accordingly and replace $2^p$ in $C$
by $\delta^{-p}$. Choosing $\delta=1/(p+1)$ gives at most
$e q^j$ blocks per level but worsens the precision factor.
Whether arbitrary merges admit a total block bound within
$\exp(O(p))\binom{p+q}p$ at visible fraction $\exp(-O(p))$
remains open. The isolation argument bounds bits and does not
by itself lower-bound the number of blocks in every implementation.
\section{What the finite states actually cost}\label{s:tests}

We distinguish rigorous checks of a given state from comparisons on sampled queries. The former can use an independent verifier with the original rows. Only the state, never the verifier, is available to the intended decoder. All tests in this section use CPU implementations.

\subsection{An exact check under exclusions}

$d=3$ and $D=2$ were fixed. With $r=s=1$, $R=1$, $p=q=2$ and $\eps=1/4$, we used $H=8$, $C=384$ and the original geometric rule $C a_\ell h_\ell^{r\alpha}\le(\eps/3)2^{-\ell-4}$. We kept orders zero through seven and certified the omitted tail directly. We compare that schedule with the new allocation below. Ordered tensor words, dyadic arithmetic and rational verification isolate errors from floating point evaluation.

For each hard mask with $M_F>0$, including $F=\varnothing$, let $d_\ell$ be the maximum absolute entry of the difference between the true and retained tensors after resolving the tag test and undoing $H$, before querying the key indices. The contraction with $u^{\otimes\ell}$ has $\ell_1$ test norm at most one. Thus with $M=M_F$ the error in either unnormalized channel, divided by $Z$, is at most
\begin{equation}\label{e:cert}
 \delta_F=3\left(\frac{1}{M}\sum_{\ell=0}^7\frac{d_\ell}{\ell!}
                  +\frac{9}{8\cdot 8!}\right).
\end{equation}
The geometric series bound uses successive ratios at most $1/9$. Maximize over masks to obtain $\delta$. For $\delta<1$ the output error is bounded by $2\delta/(1-\delta)$, also for all soft masks by the mixture proof.

The schedules comprised all 42 ordered binary parenthesizations of six fixed rows and four schedules each on two longer streams of 54 and 40 rows. One hard exclusion left $1/14576$ of the prior mass. There were 578 binary merges, 289 group replacements, 1,869 unequal splits and 491 strictly positive counter decrements. Across 2,036 hard-mask and root pairs, accounting for empty cases separately, we certified relative mass error below $0.00008755$ and output error below $0.00017512$ for all admissible queries on all 50 states. The implementation used up to 87,120 nonzero counters, far more than direct storage of the original short streams.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Cap & Roots & Probes & Max.\ mass & Max.\ output & Failures\\
\midrule
Allocated by degree & 50 & 114,076 & .000061 & .000008 & 0\\
128 & 8 & 63,004 & .05767 & .05724 & 0\\
32 & 8 & 63,004 & .16587 & .17621 & 0\\
8 (exploratory) & 8 & 63,004 & .58782 & .50000 & 57,680\\
\bottomrule
\end{tabular}
\caption{Finite grid of nonempty reads. Maximum relative mass and absolute output errors are rounded up. The three lower caps apply per block per order, on the two longer streams only. A failure exceeds $1/4$ in either metric.}\label{t:mask}
\end{table}

Table~\ref{t:mask} gives an independent grid comparison using floating point exponentials. The 19 content probes comprise zero, signed axes and equal mixtures of two different signed axes in dimension three. The mask tests include hard exclusions and attenuation by $1/2$ or $2^{-20}$. After the main trials we added an exploratory cap-eight run. Every such state fails for the zero query with no exclusions. One exact example gives mass $133365541295527/68719476736$ against $3535$. No Taylor tail is involved at zero. In a subsequent check, $e^z\ge 1+z$ implies
\[
 Z\ge M\max(1/3,\,1-\nm{\bar x_F}_\infty),
\]
where $\bar x_F$ is the true surviving mean key. Replacing the crude denominator bound in \eqref{e:cert} certifies all eight cap-128 states, with output error below $.15480$. Cap 32 remains inconclusive.

A separate check of the counter lemma used signed Euclidean vectors in dimension 64, $h=1/4$, $J=16$ and 12 streams of length 256. Across 50,025 block checks it observed up to 57 promotions in a single merge. These floating point diagnostics check \eqref{e:potential} and \eqref{e:balance}. They illustrate why an argument paying for just one split per merge would be insufficient.

\subsection{A controlled budget comparison without masks}

A second test uses the scikit-learn digits data \cite{digits} to form two sparse vector streams. A fixed permutation gives 1,400 gallery images and 397 held-out queries. Center each image on the gallery mean, project on 128 independent standard Gaussian directions and assign weights $3/4,1/4$ to the two largest coordinates in order. The response is $+1$ for digits at least five and $-1$ otherwise. An extended gallery consists of 65,536 draws with replacement from the same 1,400 images with independent Gaussian pixel noise of standard deviation three before projection. Its length is a memory stress parameter. It does not represent 65,536 independent source images. We use scale four, no tags and unit row weights. Our target is the exact response for this encoding, irrespective of its merit for classification.

For this test alone we replace the worst-case allocation by a common capacity $J$ for degrees 1 through 12. Degree zero is exact. Aggregate each consecutive group of 128 rows exactly, prune once, then use a balanced merge tree with the same signed thresholding. For each multiset of key indices retain one representative of the ordered tensor entries, multiplying by the permutation count at read time. This is standard symmetric power compression \cite{sym}. Each row has two active coordinates, so an index requires at most a pair of names and a multiplicity. All entries at degree $\ell$ are stored as integers in units of $4^{-\ell}$.

Write $z_\ell$ for the sum of pruning thresholds at degree $\ell$ in integer units, including the initial chunks. Each coordinate error at that degree is at most $4^{-\ell}z_\ell$ by the triangle inequality. The ordered query tensor has $\ell_1$ norm at most one. On our query set $|4\langle u,x\rangle|\le 4((3/4)^2+(1/4)^2)=5/2$. We retain the conservative bound $3$ used to compute the table. Thus an error ceiling for each unnormalized channel is
\[
 \eta=\sum_{\ell=1}^{12}z_\ell/\ell!+
         t\frac{3^{13}}{13!}\frac{1}{1-3/14}.
\]
For positive computed mass, $2\eta/\widehat Z$ bounds normalized error because the true normalized value is in $[-1,1]$. This diagnostic requires only the saved decrements. In contrast to \eqref{e:cert}, the tail here uses the restricted query set.

Let $B=\lfloor\log_2 t\rfloor+1$ and $b(a)=\lfloor\log_2 a\rfloor+1$. With a public count width, our allocated bit budget is
\[
 2B+1+\sum_{\ell=1}^{12}\bigl[
 b(J)+B+2\ell+1+J\{14+b(\ell)+2+B+2\ell\}\bigr].
\]
This includes count, signed sum, occupied lengths, decrement totals, two seven-bit names, power, channel, sign and magnitude. Indeed $z_\ell\le 2t4^\ell$ by the total incoming absolute mass in integer units. A raw row uses 15 bits. Uniform sampling without replacement uses as many whole rows as fit after the count, with 16 repetitions per budget. The comparison measures possible fixed-width payloads. It excludes interpreter objects, construction space and query work.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
Rows & Cap & Bits & Mean error & Sampling & Max.\ error & Max.\ ceiling\\
\midrule
1,400 & 4 & 2,427 & .08656 & .06945 & .24344 & 1.8041\\
 & 12 & 6,575 & .08556 & .03744 & .22250 & 1.4383\\
 & 32 & 16,939 & .07579 & .01623 & .17727 & .9219\\
 & 96 & 50,039 & .04880 & .00000 & .09509 & .4280\\
 & 256 & 132,783 & .01145 & .00000 & .02594 & .1027\\
 & 768 & 397,499 & .00460 & .00000 & .00984 & .0302\\
\midrule
65,536 & 4 & 2,799 & .04937 & .08463 & .15584 & 1.5306\\
 & 12 & 7,523 & .04920 & .04943 & .15584 & 1.1744\\
 & 32 & 19,327 & .04690 & .03327 & .13839 & .8305\\
 & 96 & 57,035 & .03722 & .01678 & .08451 & .4472\\
 & 256 & 151,299 & .00776 & .00948 & .01798 & .0994\\
 & 768 & 452,879 & .00335 & .00377 & .00778 & .0298\\
\bottomrule
\end{tabular}
\caption{Absolute deviations from exact softmax over 397 queries. Sampling reports the mean across repetitions. Maxima refer to the deterministic summary. The last column is the largest computed ceiling, rounded upward.}\label{t:digits}
\end{table}

Table~\ref{t:digits} shows why testing against weak controls is misleading. Constant gallery means have mean errors $.08682$ and $.04937$, respectively. The two smallest capacities on the long stream essentially reproduce the constant baseline. The two largest give lower average errors than sampling, but the gaps are smaller than one standard deviation of the sampled mean errors ($.00348$ and $.00138$). On the short stream sampling wins at every budget. At 21,011 bits the entire short stream already fits. A simple occupied-pair histogram stores the exact long-stream attention function in 495,571 bits. A stronger control changes the comparison materially. There are $M=2\cdot128\cdot127$ row types. The vector of type counts can be encoded with $t$ ones and $M-1$ separators, or ranked among the $\binom{t+M-1}{M-1}$ weak compositions. Including $B$ bits for the count, ranking takes only 8,420 bits and 89,873 bits, respectively. This preserves every unmasked read, discards order and permits exact merging. It fits both long-stream budgets where the tensor summary improves meaningfully over the constant and sampling controls. These data favor exploiting the finite alphabet first.

A more detailed comparison on the same projection \cite{pair} gives still smaller lossless descriptions. For $l$ occupied signed cells, encode $l$, its support among $M$ cells and a positive composition of $t$ into $l$ parts. With the length field this costs
\[
 B+\lceil\log_2(M+1)\rceil+
 \Big\lceil\log_2\binom{M}{l}\Big\rceil+
 \Big\lceil\log_2\binom{t-1}{l-1}\Big\rceil .
\]
The 930 occupied cells in the short gallery take 7,394 bits. For the long gallery, encoding the 256 signed row totals followed by a weak composition over 127 columns per row takes 78,941 bits. These data-dependent lengths concern exact counts on the two observed galleries. The 8,420 and 89,873 bit budgets above cover all galleries of those lengths.

\subsection{Repeating the mask audit with symmetric words}

We repeated the 50 schedules with one representative per sorted
word. Here $s=1$, so all multiplicity is on the query.
For $\ell=0,\ldots,7$ allocate as in \eqref{e:alloc}, replacing
$S$ by its truncated sum and $\eta$ by
$(1/96-9/(8\cdot8!))/384$. The dyadic exponents are
$18,18,17,16,15,13,12,10$. The integer check verifies the
budget after rounding. Compared with the earlier geometric
schedule, $\sum_{\ell=0}^7(1+\ell)J_\ell$ falls from
2,564,096 to 1,691,648. Peak occupied counters drop from
87,120 to 16,246. For the 2,032 nonempty hard cases we evaluate
\eqref{e:cert} in rational arithmetic. The maximum entry error
on sorted words also controls the expanded array by symmetry.
The mass and output bounds are below $.00008604$ and $.00017208$.
All empty cases are recognized. A separate exact check compares
8,107 coefficients of the factored and enumerated soft reads.
These states remain expensive for such short streams.

\subsection{A rare slice at a small counter cap}

For a limited test of the block rule, generate 100,000 unit-weight
rows in $d=D=512$, $r=1$, $s=2$, $p=q=2$. The first 99,900 carry
tags $\{0,1\}$ and cycle through 32 leading value coordinates.
The last 100 carry $\{2,3\}$ and share a different leading coordinate.
Give the leading coordinate a uniform amplitude in $[.90,.91]$.
Normalize independent positive Pareto draws of shape 1.2 to
total $.06$ on the remaining coordinates, and independently to
a uniform total between $.001$ and $.005$ for the keys.

Query at zero excluding $\{0,1\}$. Only degree zero enters.
Divide by eight, round toward zero in steps of $1/64$ and
apply one magnitude decrement after aggregating. Compare a
single global table of capacity 64 to two blocks of capacity
32 each, one per tag set. Both report mass 100. The global
decrement deletes the rare value signal, giving Euclidean error
$.9052$. The visible block gives $.0304$ or less. A uniform
sample of 64 rows without replacement misses the entire slice
with probability $\binom{99900}{64}/\binom{100000}{64}=.9380$
to four places. The comparison fixes counter capacity for two
pruned tables, not bits across different estimators.
It tests one read under caps below the general prescription.
Neither arbitrary merge order nor superiority over an optimal
code for quantized rows follows. In particular $u=0$ deliberately
isolates the mask, without testing angular accuracy.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.35cm,y=.35cm,font=\footnotesize]
\foreach \y/\label in {0/16,1/32,2/64,3/128,4/256,5/512,6/1024,7/2048}{
\draw[graytext!25] (0,\y)--(3,\y);
\node[left] at (0,\y){\label};}
\foreach \x/\lab in {0/32,1/128,2/512,3/2048}{\node[below] at (\x,-.15){\lab};}
\draw[navy,line width=1.6pt] plot[mark=square*] coordinates {(0,1)(1,3)(2,5)(3,7)};
\draw[pine,thick] plot[mark=triangle*,mark size=2.2pt] coordinates {(0,1)(1,3)(2,4)(3,4)};
\draw[clay,thick] plot[mark=*] coordinates {(0,1)(1,2)(2,2)(3,2)};
\draw[graytext,thick] plot[mark=diamond*] coordinates {(0,0)(1,0)(2,0)(3,0)};
\node[right,navy] at (3,7){$r=1.6$ and $2$};
\node[right,pine] at (3,4){$r=4/3$};
\node[right,clay] at (3,2){$r=1.2$};
\node[right,graytext] at (3,0){$r=1$};
\node at (1.5,-2.1){Dimension $d$};
\end{tikzpicture}
\caption{Sparsity scale $\min(d,4^{1/\alpha})$ for $s=2$
on logarithmic axes, setting it to $d$ at $\alpha=0$.
An equal-amplitude unit $\ell_r$ vector on $j$ entries has
Euclidean length $j^{-\alpha}$. The plotted scale is where
that length reaches $1/4$, capped at the dimension.
It is an analytic illustration, not a bit measurement.}
\end{figure}
\section{Consequences and limits}

One interpretation of the theorem is operational. A designer can change the memory cost of a uniform response guarantee by changing the geometry used to address stored examples. For scalar readout from Euclidean keys, replacing the Euclidean query ball by the unit $\ell_1$ ball changes a linear dimension obstruction to logarithmic dependence at fixed error. This is a restriction of the available questions. Merely rescaling the query and increasing $R$ to compensate loses control of the constants. Likewise, for probability vectors a small coordinatewise error need not imply a small total variation or log-loss error.

The theorem allows arbitrary hard exclusions but bounds how many tags a row carries and how many a query can touch. Large $p,q$ or a large logit scale can make the stated construction vastly larger than lossless storage. Input normalization alone may also remove useful signal. The result concerns a fixed sequence of rows. It says nothing about feedback into future keys, multi-layer stability, training time or language model quality. Establishing which query geometry can be learned while retaining task performance is an empirical question left open here.


\begingroup\small
\begin{thebibliography}{99}
\bibitem{liberty} E. Liberty, A. Andoni and E. Kleiner. Nearly Optimal Attention Coresets. \arx{2605.05602}.
\bibitem{haris} T. Haris and K. Onak. Compression Barriers for Autoregressive Transformers. \arx{2502.15955}.
\bibitem{balance} E. Kochetkova, K. Sheth, I. Han, A. Zandieh and M. Kapralov. Streaming Attention Approximation via Discrepancy Theory. \arx{2502.07861}.
\bibitem{chen} J. Y. Chen, Y. Feng, P. Indyk, M. Kapralov, E. Kochetkova and B. Prokhorov. \href{https://borowiecki.dev/pdf/2606.07205}{Towards Tight Bounds for Streaming Attention}. \arx{2606.07205}.
\bibitem{he} J. He and D. Yu. Finite-Horizon Observability and Streaming Complexity of Softmax Attention. \arx{2612.10650}.
\bibitem{entropy} M. Kossaczk\'a and J. Vyb\'iral. Entropy numbers of finite-dimensional embeddings. \arx{1802.00572}.
\bibitem{nelson} J. Nelson, H. L. Nguy\~{\^e}n and D. P. Woodruff. \href{https://www.cs.cmu.edu/afs/cs/user/dwoodruf/www/nnw12.pdf}{On deterministic sketching and streaming for sparse recovery and norm estimation}. 2012.
\bibitem{performer} K. Choromanski et al. Rethinking Attention with Performers. \arx{2009.14794}.
\bibitem{taylor} T. C. Nauen, S. Palacio and A. Dengel. TaylorShift. \arx{2403.02920}.
\bibitem{kutz} K. Kutzkov. Deterministic algorithms for skewed matrix products. STACS, 2013. \arx{1209.4508}.
\bibitem{merge} P. K. Agarwal et al. \href{https://cse.hkust.edu.hk/~yike/pods12-mergeable.pdf}{Mergeable Summaries}. PODS, 2012.
\bibitem{bgp} J. Brakensiek, V. Guruswami and A. Putterman. Multiplicative Error Set System Sparsification: A Simpler Proof via Chain Length Contraction. \arx{2605.01508}.
\bibitem{pair} K. Tyagi. \emph{What pair interactions must attention keep?} Companion manuscript, 2027.
\bibitem{private} K. Tyagi. \emph{Deterministic summaries for exclusion queries}. Revision of \emph{Attention with sparse inhibition}, 2027. All arguments needed here are given in full.
\bibitem{sun} OpenAI. \href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/An-exponential-bound-for-sunflowers-November-24-2026/paper.pdf}{An exponential bound for sunflowers}. Preprint, November 2026.
\bibitem{spread} S. Lovett (lecturer) and A. Ostuni (TA). \href{https://www.ias.edu/sites/default/files/Sunflowers\%20Lecture\%20Notes_1.pdf}{PCMI lecture series: from sunflowers to thresholds}. July 2025, pp. 10--11.
\bibitem{digits} E. Alpaydin and C. Kaynak. \href{https://doi.org/10.24432/C50P49}{Optical Recognition of Handwritten Digits}. UCI Machine Learning Repository, 1998. Test portion as packaged by scikit-learn.
\bibitem{sym} J. Buckman, C. Gelada and S. Zhang. \href{https://manifestai.com/articles/symmetric-power-transformers/}{Symmetric Power Transformers}. Manifest AI, 2024.
\end{thebibliography}
\endgroup
\end{document}